\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The ultrametric Ramsey exponent tends to zero at distortion two}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathcal R}
\newcommand{\lab}{\lambda}
\title{The ultrametric Ramsey exponent\\ tends to zero at distortion two}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We answer a question of Naor and Tao. For every $a>0$ there is a
distortion $D>2$ and there are arbitrarily large finite metric spaces
$X$ in which every subset that embeds into an ultrametric with
distortion at most $D$ has cardinality less than $|X|^a$.
The construction assigns independent labels to each leaf of a tree
at each level. Two graphs control distances between children of a node.
One determines which pairs of children can be joined by short steps.
The other allows these steps while keeping many pairs of labels
without a common neighbor. A count over the branching nodes rules out
all large subsets simultaneously.
\end{abstract}

\section{The exponent}

For a finite metric space $X=(X,d)$ and $D\ge1$, let $\R_D(X)$
be the largest size of a set $S\subseteq X$ admitting an ultrametric
$\rho$ on $S$ with
\begin{equation}\label{eq:bi}
 d(x,y)\le\rho(x,y)\le Dd(x,y)\qquad(x,y\in S).
\end{equation}
Only distances within $S$ occur in this definition. For $D>2$ let
$\theta^*(D)$ be the supremum of the positive exponents $a$ for
which $\R_D(X)\ge |X|^a$ for every sufficiently large finite metric
space $X$. The threshold phenomenon for the nonlinear Dvoretzky
problem was established by Bartal, Linial, Mendel and Naor~\cite{BLMN}.
In particular, positive exponents are available for every $D>2$,
as also follows from \cite[Theorem~1.2]{NT}.

\begin{theorem}\label{thm:main}
For every integer $p\ge2$ there is a $D_p>2$ and there are arbitrarily
large finite metric spaces $X$ satisfying
\[
 \R_{D_p}(X)<|X|^{1/p}.
\]
Consequently $\lim_{\varepsilon\downarrow0}\theta^*(2+\varepsilon)=0$.
\end{theorem}

This answers the first question in the paragraph immediately preceding
the acknowledgments of \cite[p.~5]{NT}. It also precludes any uniform
positive exponent at distortion two for ultrametric targets.

The argument uses the following necessary condition for \eqref{eq:bi}.
If $x_0,\ldots,x_s$ belong to $S$ and
$d(x_{j-1},x_j)\le r$ for all $1\le j\le s$, then
\begin{equation}\label{eq:chain}
 d(x_0,x_s)\le Dr.
\end{equation}
This follows by iterating the strong triangle inequality for $\rho$.
We will arrange short steps between certain children of a node.
Two steps of length $r$ with a common endpoint force the other
endpoints to be within $2r$ in any metric. Our construction allows
a change of endpoint inside the middle child, so that the chain
condition can fail even though the triangle inequality holds.

\section{Two auxiliary graphs}

Write $[b]=\{1,\ldots,b\}$. An induced three-vertex path consists of
three distinct vertices $i,j,k$ with $ij,jk$ edges and $ik$ a nonedge.

\begin{lemma}\label{lem:H}
For each integer $p\ge2$ there are integers $B\ge2$, $K\ge1$
and a simple graph $H$ on $[B]$ such that
\[
 K+1\le B^{1/(2p)}
\]
and every vertex set inducing no three-vertex path in $H$ has size at
most $K$.
\end{lemma}
\begin{proof}
Choose $B$ large and put $s=\lceil 4\log_2 B\rceil$.
In the random graph with independent edge probabilities $1/2$,
the probability of a clique or independent set of size $s$ is at most
$2B^s 2^{-s(s-1)/2}<1$. Fix a graph with neither.
In an induced subgraph without an induced three-vertex path, every
component is complete, as seen by taking a shortest path between
two nonadjacent vertices in a component. One representative from each
component gives an independent set. Hence $K=(s-1)^2$ works, and
$K+1\le B^{1/(2p)}$ for all sufficiently large $B$.
\end{proof}

\begin{lemma}\label{lem:G}
For every $0<q<1$ there are an integer $T\ge1$ and a symmetric
relation $G$ on $[T]$ such that for every $A,C\subseteq[T]$
of sizes at least $qT$ both of the following hold.
\begin{enumerate}
\item Some $a\in A$ and $c\in C$ satisfy $aGc$.
\item Some $a'\in A$ and $c'\in C$ have no common $G$-neighbor.
\end{enumerate}
The two sets may overlap, and loops are allowed in $G$.
\end{lemma}
\begin{proof}
Choose an integer $b$ with $bq^2>\log 4$ and then $T$ with
$qT>(2b)^2$. Draw $b$ independent, uniform permutations of $[T]$,
joining each element to its image under each permutation and taking
the symmetric relation. For fixed $A,C$, the probability that a single
permutation sends no element of $A$ into $C$ is at most
$(1-|C|/T)^{|A|}$ by sampling without replacement. Thus the
probability of failure of the first property for any such pair is at
most $4^T\exp(-bq^2T)<1$.
The second property holds for every outcome. Each label has at most
$2b$ neighbors and thus shares a neighbor with at most $(2b)^2$
labels. Fix any $a'\in A$ and choose $c'$ outside this list in $C$.
\end{proof}

\section{A metric on words}

Fix $p,H,B,K$ as in Lemma~\ref{lem:H}, put $q=B^{-4p}$ and take
$T,G$ from Lemma~\ref{lem:G}. For an integer $h\ge1$ consider the
leaves $X=[B]^h$ of the rooted tree of prefixes. Every leaf $x$ has
a label $\lab_j(x)\in[T]$ for each $1\le j\le h$.
For now the labels are arbitrary.

Put $d(x,x)=0$. For distinct $x,y$, let $j$ be their first differing
coordinate, let $r=4^{h-j}$, and write $i=x_j$, $k=y_j$,
$a=\lab_j(x)$ and $c=\lab_j(y)$. Define
\begin{equation}\label{eq:metric}
 d(x,y)=
 \begin{cases}
 r & ik\in E(H),\ aGc,\\
 r+\tfrac12 & ik\in E(H),\ \text{$aGc$ fails},\\
 2r & ik\notin E(H),\ \text{$a,c$ have a common $G$-neighbor},\\
 2r+\tfrac12 & ik\notin E(H),\ \text{otherwise}.
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:metric}
For every labeling, $d$ is a metric.
\end{lemma}
\begin{proof}
Symmetry and separation are immediate. Take three distinct words and
the first coordinate $j$ at which they are not all equal, of scale
$r=4^{h-j}$. Within a child of this prefix the distances are at most
$2r/4+1/2\le r$, and all nonzero distances are at least $1$.
If two words are in one child and the third in another, the two
cross distances are at least $r$ and differ by at most $1/2$, since
the pair of children is fixed. This gives all triangle inequalities.

If the three children are distinct, every side is at least $r$.
A violation would require two sides of length $r$ and the third
of length $2r+1/2$. But the label at their common endpoint is then
a common $G$-neighbor of the other two labels, excluding the last
case of \eqref{eq:metric}.
\end{proof}

Set
\[
 \Delta_h=2+\frac{1}{4\cdot4^h}.
\]
At every scale in \eqref{eq:metric}, $\Delta_h r<2r+1/2$.
For a subset $S$ of leaves and a prefix $v$ of length $j-1$, write
$S_{vi}$ for the leaves of $S$ with prefix $vi$ and set
\[
 A_{vi}=\{\lab_j(x):x\in S_{vi}\}.
\]
Call a child $vi$ heavy if $|A_{vi}|\ge qT$.

\begin{lemma}\label{lem:heavy}
If $S$ satisfies \eqref{eq:bi} with $D=\Delta_h$, then at every prefix
there are at most $K$ heavy children.
\end{lemma}
\begin{proof}
Suppose the heavy children include $i,j',k$ forming an induced path
in $H$, in that order. The first part of Lemma~\ref{lem:G} applied to
the two successive pairs of label sets supplies a length-$r$ step
from $S_{vi}$ to $S_{vj'}$ and another from $S_{vj'}$ to $S_{vk}$.
Within each of these children any two leaves are at distance at most
$r$. Thus every leaf of $S_{vi}$ can be joined to every leaf of
$S_{vk}$ by a chain in $S$ with steps at most $r$.
By the second part of Lemma~\ref{lem:G} some such endpoints have
labels without a common neighbor. Since $ik$ is a nonedge, their
distance is $2r+1/2$, contrary to \eqref{eq:chain}.
Lemma~\ref{lem:H} now bounds the number of heavy children.
\end{proof}

\section{Counting labelings}

Choose all $\lab_j(x)$ independently and uniformly from $[T]$.
We show that for sufficiently large $h$ there is a labeling for
which no $S$ of size
\[
 m=\lceil B^{h/p}\rceil
\]
satisfies the conclusion of Lemma~\ref{lem:heavy}.

Fix such an $m$-set $S$ of words and form its tree of prefixes.
Call a node branching if at least two of its children meet $S$.
There are at most $m-1$ branching nodes. Indeed, summing the number
of occupied children minus one over the internal nodes gives $m-1$.

At each branching node, designate at most $K$ occupied children as
unrestricted. For each remaining occupied child prescribe a set of
fewer than $qT$ allowed labels at the corresponding coordinate.
There is no prescription at nodes with only one occupied child.
The number of possible prescriptions is at most
\[
 M^m,\qquad M=2^{B(T+1)},
\]
since each child needs at most one bit for the designation and
$T$ bits for a label set. If $S$ has at most $K$ heavy children at
every node, it satisfies some prescription. Indeed one can designate
the heavy children and use the actual sets of labels for the others.
This enumeration lets the choices depend on the labeling.

Fix a prescription. Let $\ell(x)$ count the restricted children on
the path to $x\in S$. Then
\begin{equation}\label{eq:mass}
 \sum_{x\in S} B^{-\ell(x)}\le (K+1)^h.
\end{equation}
To see this, give the root weight one. Each unrestricted child,
including any sole occupied child, inherits the parent's weight.
Each restricted child receives $1/B$ times that weight. The sum over
occupied children is at most $K+1$ times their parent's weight,
which proves \eqref{eq:mass} by induction.

Each restriction on a leaf at a given level tests a distinct
independent label. By the arithmetic--geometric mean inequality,
the probability that $S$ satisfies this prescription is at most
\begin{align*}
 q^{\sum_{x\in S}\ell(x)}
 &=\left(\prod_{x\in S}B^{-\ell(x)}\right)^{4p}\\
 &\le\left(\frac{(K+1)^h}{m}\right)^{4pm}
 \le B^{-2hm}.
\end{align*}
There are at most $B^{hm}$ choices of $S$. The union bound over
these choices and their prescriptions gives at most
\[
 B^{hm} M^m B^{-2hm}=(M/B^h)^m<1
\]
once $B^h>M$. Here $B,T$ and $M$ were fixed before $h$ was chosen.
Fix one such $h$ and a labeling avoiding all these events.
Lemma~\ref{lem:heavy} and restriction to subsets give
\begin{equation}\label{eq:one}
 \R_{\Delta_h}(X)\le m-1<B^{h/p}=|X|^{1/p}.
\end{equation}

\section{Keeping the distortion fixed}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the single labeled metric space in \eqref{eq:one} and set
$D_p=\Delta_h$ for this fixed choice of $h$. We recall the metric
composition argument of \cite[Section~2]{BLMN}.
Let $u$ be the smallest positive distance in $X$, let $v$ be its
diameter, and put $\gamma=u/(2v)$. For $t\ge1$ give $X^t$ the
distance zero on the diagonal and otherwise
\[
 d_t(z,w)=\gamma^{j-1}d(z_j,w_j)
\]
at the first coordinate $j$ where $z,w$ differ. This is a metric.
At the first coordinate where three words are not all equal, either
all three symbols differ and the triangle inequality follows from $d$,
or two cross distances are equal and at least $\gamma^{j-1}u$,
while the third is at most $\gamma^jv$.

In any subset of $X^t$ satisfying \eqref{eq:bi} for $d_t,D_p$,
consider a fixed prefix of length $j-1<t$. Pick one representative
for each occupied next symbol. Their distances are exactly those of
the selected symbols in $X$ multiplied by $\gamma^{j-1}$. Restricting
and rescaling the ultrametric shows that there are at most
$\R_{D_p}(X)$ such symbols. Counting down the tree gives
\[
 \R_{D_p}(X^t,d_t)\le\R_{D_p}(X)^t< |X^t|^{1/p}.
\]
The cardinalities tend to infinity at the same distortion.
Thus for every $2<D\le D_p$, no exponent at least $1/p$ can hold
for all sufficiently large spaces. It follows that
$0\le\theta^*(D)\le1/p$ throughout this interval.
Letting $p$ tend to infinity proves the limit.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project proves the right-limit assertion of
Theorem~\ref{thm:main} in \texttt{Jump.naor\_tao\_right\_limit}.
It defines the exponent by the supremum of
the positive exponents guaranteed for every sufficiently large finite
metric space. The finite construction and amplification give
\texttt{Jump.large\_obstructions}. The formal proof uses finite counts for both auxiliary
graphs and the labels. It bounds the number of patterns induced by a
disjoint union of cliques in the first graph. For the second graph,
it counts lists of ordered pairs and removes edges incident to vertices of
high degree. It takes the tree height to be a multiple of $p$ and uses
repeated squaring for the last amplification step.
The positive lower bound for each fixed $D>2$ cited from the literature
is not required for this limit proof in Lean, which uses the convention
that the real supremum of the empty set is zero.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, wrote the manuscript and the Lean code,
and conducted the internal reviews.
There has been no independent human verification.

\end{document}